\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{124766}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\theoremstyle{plain}

\hypersetup{pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1, December 19, 2026}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 19, 2026\\[3pt]\small Working paper, v1}
\newcommand{\disclosure}{%
  \paragraph*{Author's note.}
  OpenAI Codex developed the arguments and drafted the manuscript at the author's direction.
  Separate Codex reviewers checked the local proofs. This working paper has not undergone
  human peer review. The cited preprint theorems are used as stated, without an
  independent audit of their proofs. This version is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\hypersetup{pdftitle={Prime sums and differences on adaptive digit sets}}
\title{\bfseries Prime sums and differences on adaptive digit sets}
\newcommand{\T}{\mathbb T}
\newcommand{\Maj}{\mathfrak M}
\newcommand{\Min}{\mathfrak m}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\KX}{k_*(X)}
\begin{document}
\maketitle

\begin{abstract}
Suppose every subset of the even targets in $[X,2X]$ with few prime
representations has normalized $k$-fold additive energy at least
$X^{-t-o(1)}$. We treat sums and differences of size comparable to $X$
separately. Predict the bits of $u<2^H$ from low to high using any rule
depending on preceding bits. Among strings with $m$ wrong predictions,
at most a fraction $(t+o(1))^m$ give exceptional targets $2^{H+1}+2u$
when $m\to\infty$, $m=o(H)$, $km/H\to\infty$ and $\log k=o(H)$.
The base $t$ is sharp given only the energy hypothesis. A second bound
gives at most $M^{t+o(1)}$ exceptions on full two-choice digit trees of
$M$ leaves spanning the scale, even for certain growing bases. The proofs
allow integer carries and give simultaneous bounds along finite Collatz
trajectories. Assuming Wang's energy estimates gives $t=0.12348$ for
both signs or, alternatively, $29/225$ for sums alone. Independently,
we deduce $t=3/8$ for both signs from a fourth-moment estimate stated
by Zhou, Zou, Yang, Miao and Yang under Dirichlet GRH.
\end{abstract}

\section{Sparse targets and the arithmetic hypothesis}

Take $B=10^4$, $X=2B^h$ and consider the $M=2^h$ even integers
\begin{equation}\label{eq:example}
 n=X+2\sum_{j=0}^{h-1}a_j B^j,\qquad a_j\in\{0,1\}.
\end{equation}
Here $M=(X/2)^{0.075257\ldots}$. A bound of $X^{0.12348+o(1)}$ on
the total number of exceptions in $[X,2X]$ would allow every one of
these integers to be exceptional. Under an additive energy bound with
the same exponent, we obtain at most $X^{0.00929279\ldots+o(1)}$
exceptions in \eqref{eq:example}. The distinction is that the energy
bound applies to the intersection of the exceptions with any given
family. We can thus use the digits to bound the energy of the
intersection from above.

For a large positive integer $X$ and even $n\in[X,2X]$, count ordered
pairs of primes by
\[
 \begin{aligned}
 R_+(n)&=\#\{(p,q)\in\mathbb P^2:p+q=n\},\\
 R_-(n)&=\#\{(p,q)\in\mathbb P^2:q-p=n,\ X<p\le 2X<q\le 4X\},
 \end{aligned}
\]
where $\mathbb P$ denotes the primes. For fixed $b_+,b_->0$ the
corresponding exceptional sets $S_+(X),S_-(X)$ consist of such $n$
satisfying, respectively,
\[
 R_+(n)\le b_+\frac{n}{(\log n)^2},\qquad
 R_-(n)\le b_-\frac{X}{(\log X)^2}.
\]
All logarithms are natural unless marked. For a finite set of integers
$A$ and a positive integer $k$ write
\[
 E_k(A)=\#\{(x_1,\ldots,x_{2k})\in A^{2k}:
               x_1+\cdots+x_k=x_{k+1}+\cdots+x_{2k}\}.
\]
Thus $E_k(A)/|A|^{2k}$ is the probability of equal sums for two
independent uniform samples of size $k$ with replacement.

\begin{hypothesis}[Energy of subsets]\label{hyp:energy}
For a specified sign, fixed $0<t<1$ and order $k=k(X)$, every
nonempty $A\subseteq S_\pm(X)$ satisfies
\begin{equation}\label{eq:energy}
 E_k(A)\ge |A|^{2k}X^{-t-o(1)}
\end{equation}
as $X\to\infty$, uniformly in $A$.
\end{hypothesis}

One can use a single sign throughout. For two signs we assume
\eqref{eq:energy} for each separately with the same $k$ and an exponent
$t$ valid for both. An exception means failure of at least one of the
chosen tests. The difference test concerns pairs at distance $n\ge X$,
with no condition of consecutiveness. The bounds below permit isolated
exceptions and give no conclusion for fixed gaps.

\begin{theorem}[Sparse prediction errors]\label{thm:spheres}
Put $X=2^{H+1}$. For each $0\le i<H$, predict bit $i$ of an integer
$0\le u<2^H$ by a deterministic function of bits $0,\ldots,i-1$,
starting at the least significant bit. Let $\mathcal U_m$ consist of
those $u$ for which exactly $m$ predictions are wrong. Assume
Hypothesis~\ref{hyp:energy} at these scales, with
\[
 m\to\infty,\qquad m=o(H),\qquad km/H\to\infty,\qquad \log k=o(H).
\]
Uniformly in the prediction rules,
\begin{equation}\label{eq:main}
 \frac{\#\{u\in\mathcal U_m:X+2u\text{ is exceptional}\}}{\binom Hm}
 \le (t+o(1))^m.
\end{equation}
The base $t$ cannot be decreased using \eqref{eq:energy} alone.
\end{theorem}

The mistake positions determine all bits recursively, so
$|\mathcal U_m|=\binom Hm$. Fixed predictions give the ordinary
Hamming sphere about any binary string. Predicting zero throughout
and taking $m=\lceil(\log H)^3\rceil$ gives all strings with precisely
that many ones, with no restriction on their positions. The family has
size $X^{o(1)}$. For this example and for the digit and trajectory
bounds below we can take
\begin{equation}\label{eq:order}
 \KX=\left\lfloor\frac{\log X}{(\log\log X)^2}\right\rfloor .
\end{equation}
At this order the condition $km/H\to\infty$ becomes
$m/(\log H)^2\to\infty$.

\paragraph{Alternative analytic inputs.}
Write $L=1+\log(2X)$. Wang \cite[Theorem 1.1(ii), pp.~3--4]{wang}
states a lower bound of the form
\[
 E_k(A)\ge |A|^{2k}X^{-3087/25000}L^{-C-11k},
 \qquad 1\le k\le c\,\frac{(\log X)\log\log L}{(\log L)^2}
\]
for both signs, with a saving of $L^k$ for differences. We use
the full interval for sums. The sum-only alternative
\cite[Theorem 1.2, p.~5]{wang} gives $29/225$ in place of $3087/25000$
with its own fixed threshold. Both statements use the generalized
Riemann hypothesis for Dirichlet $L$-functions (Dirichlet GRH).
We take the indicated energy estimates as hypotheses. The upper order
divided by $\KX$ tends to infinity, and
$(C+11\KX)\log L=o(\log X)$. Thus either estimate supplies
\eqref{eq:energy} at order \eqref{eq:order}.
Section~\ref{sec:arcs} proves a separate implication from a smooth
fourth moment stated under Dirichlet GRH in \cite[Proposition~6.2]{zhou}.
It supplies $t=3/8$ for both signs and does not use Wang's estimates.

\paragraph{Related results.}
Cumberbatch \cite[abstract]{cumberbatch} gives a power saving for
Goldbach exceptions in a fixed base with a fixed set of at least two
allowed digits. Our hypotheses concern low counts of representations,
and the digit rules may depend on the preceding digits. For polynomial
targets, Alth\"ofer, Chen, Perelli and Pintz \cite[\S\S3--4]{acpp}
combine prime moments with bounds for subsets of a thin sequence.
Droll \cite[abstract]{droll} studies energy lower bounds for subsets of
Goldbach exceptions. Li and Liu \cite[abstract]{liliu} use a common
fourth moment for prime sums and differences. On the combinatorial side,
Kova\v{c} \cite[Corollary~2]{kovac} proves the sharp energy bound on
the discrete cube with coordinatewise addition. Our additions take
place in the integers. The same digit tuple can force a nonzero carry
into the next digit, which leads to a cyclic moment at each step.

\section{Adaptive digit trees}\label{sec:digits}

Read the first $h$ base-$B$ digits of an integer from low to high,
that is, read its successive residues modulo $B,B^2,\ldots,B^h$.
At each prefix allow one or two next digits. In the two-child case
require their difference to be coprime to $B$. Each final prefix
specifies at most one integer, whose higher digits are unrestricted.
We may apply a common injective affine map to the resulting integers
and retain any outputs in $[X,2X]\cap 2\mathbb Z$. Rational coefficients
are allowed when the retained outputs are integers. The map preserves
all equal-sum equations, since the translations cancel and the slope
is nonzero.

\begin{theorem}[Two choices per digit]\label{thm:tree}
Assume Hypothesis~\ref{hyp:energy} at order \eqref{eq:order}. Suppose
$B\ge2$ is an integer, possibly varying with $X$, with
\[
 \log B\le (\tfrac12+o(1))\log\log X,\qquad
 h=O(\log X/\log B).
\]
The number of exceptional outputs is at most
\begin{equation}\label{eq:tree}
 \exp\left((t+o(1))\frac{\log X}{\log_2 B}\right).
\end{equation}
If every branch splits, every final prefix supplies a retained output,
and $h\log B\sim\log X$, this gives $M^{t+o(1)}$ for $M=2^h$.
\end{theorem}

After arbitrary pruning the bound is still \eqref{eq:tree}, expressed
in terms of the scale and the base. The power of $M$ uses the size
of a full family. For \eqref{eq:example} the exponent of $X$ in
\eqref{eq:tree} is $t/\log_2(10^4)$ up to $o(1)$. For
$B$ of order $\sqrt{\log X}$ a full family spanning the scale has
$M=X^{o(1)}$.

\subsection{Controlling the carry}

Write $e(x)=\exp(2\pi i x)$, and use probability measure on
$\T=\mathbb R/\mathbb Z$. For a finite set $A$ of integers let
$f_A(\theta)=\sum_{x\in A}e(-x\theta)$. Orthogonality gives
$\int_\T |f_A|^{2k}=E_k(A)$.

\begin{lemma}\label{lem:carry}
Write $A$ as the disjoint union of the sets $d+B A_d$ for the first
digits $d$. For a tuple $(d_1,\ldots,d_{2k})$ put
$\Delta=\sum_{i\le k}d_i-\sum_{i>k}d_i$. Then
\begin{equation}\label{eq:carry}
 E_k(A)\le
 \sum_{\Delta\equiv0\bmod B}\prod_{i=1}^{2k} E_k(A_{d_i})^{1/(2k)} .
\end{equation}
\end{lemma}
\begin{proof}
A contributing tuple requires $B\mid\Delta$. Its tails must satisfy
the equation with right side $-\Delta/B$. By Fourier inversion the
count is the integral of the first $k$ tail sums times the conjugates
of the last $k$, multiplied by a phase of modulus one. Taking absolute
values and applying H\"older with $2k$ equal exponents gives the
product in \eqref{eq:carry}, uniformly in the shift. Summing proves
the assertion.
\end{proof}

\subsection{The cyclic moment}

For all sufficiently large $k$ define
\begin{equation}\label{eq:digitD}
 D=\log_2\!\left(\frac{1}{B^{-1}+2\log k/\sqrt{k}}\right),
 \qquad a=1-\frac{D}{2k}.
\end{equation}
Uniformly in $B\ge2$ we have $0<D=O(\log k)$ and $a\ge3/4$.

\begin{lemma}\label{lem:cyclic}
There exists $\eta_k\ge0$ tending to zero, independent of $B$ and
$p\in[0,1/2]$, such that
\[
 \frac{1}{B}\sum_{\nu\bmod B}
   \left|(1-p)^a+p^a e(\nu/B)\right|^{2k}\le e^{\eta_k}.
\]
\end{lemma}
\begin{proof}
Put $W=(1-p)^a+p^a$ and $u=p^a/W$. For $p\le(\log k)^{-2}$,
$\log W\le W-1$ and the mean value theorem in the exponent give
\[
 2k\log W\le D\big((1-p)^a|\log(1-p)|+p^a|\log p|\big)=o(1).
\]
At zero use the continuous extension. The error is uniform since
$a\ge3/4$ and the right side is $O(\log\log k/\sqrt{\log k})$.
The triangle inequality now suffices.

Otherwise $p\le u\le1/2$, and concavity gives $W^{2k}\le2^D$.
After division by $W^{2k}$ each summand is
$(1-4u(1-u)\sin^2(\pi\nu/B))^k$. The zero frequency contributes
$1/B$ to this normalized mean. Pairing the remaining frequencies,
using $\sin(\pi x)\ge2x$ on $[0,1/2]$ and comparing a decreasing
Gaussian sum with its integral bounds their contribution by
\[
 \frac2B\int_0^\infty\exp(-8ku x^2/B^2)\,dx
   =\sqrt{\frac{\pi}{8ku}}\le\frac{2\log k}{\sqrt k}.
\]
The definition of $D$ completes the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}]
For every nonempty subset $A$ of the inputs, we claim that
\begin{equation}\label{eq:digit-upper}
 E_k(A)\le e^{h\eta_k}|A|^{2k-D}.
\end{equation}
At depth zero the single element has energy one. At the root write
$N_d=|A_d|$, $N=|A|$. By induction the factors in
\eqref{eq:carry} are at most $e^{(h-1)\eta_k/(2k)}N_{d_i}^a$.
Extract $e^{(h-1)\eta_k}N^{2k-D}$. If only one child is occupied,
the remaining factor is one. For two children, put $p$ equal to
the smaller relative size and let $d,d'$ be the digits in decreasing
order of size of the children. Cyclic orthogonality gives the remaining
factor as
\[
 \frac1B\sum_{\nu\bmod B}
 \left|(1-p)^a+p^a e((d'-d)\nu/B)\right|^{2k}.
\]
The digit difference permutes the frequencies, so
Lemma~\ref{lem:cyclic} proves \eqref{eq:digit-upper}.

Take $A$ to be the inputs giving exceptions for one sign and suppose
$A\ne\varnothing$. By affine invariance and \eqref{eq:energy},
\[
 D\log|A|\le(t+o(1))\log X+h\eta_k.
\]
The last term is $o(\log X)$. By \eqref{eq:digitD},
$D=\log_2 B-\log_2(1+2B\log k/\sqrt k)$. For
$B\le k^{1/4}$ the correction is $o(1)$. For larger $B$ in the
stated range it is $o(\log k)=o(\log B)$, since
$\log k\sim\log\log X$. Thus $D\sim\log_2 B$. This gives
\eqref{eq:tree}, with any factor of two for the two signs absorbed
in the error.
\end{proof}

\begin{remark}
For fixed $B$ the same proof needs only arbitrarily large fixed
orders, provided the thresholds are independent of the order.
Take the upper limit as $X\to\infty$ first and then let $k$ tend
to infinity. For $\log B\sim\alpha\log\log X$ with fixed
$\alpha>1/2$, order \eqref{eq:order} gives
$D\sim\tfrac12\log_2 k$ and hence the bound $M^{2\alpha t+o(1)}$
in a full family spanning the scale.
\end{remark}

\section{A weighted bound for prediction errors}\label{sec:mistakes}

For a sparse binary sphere the estimate at $B=2$ can exceed the size
of the whole family. To retain the information that a path makes few
mistakes, we assign a weight $z$ to each wrong prediction.
The exponent below is chosen so that $(1+z)^D=2$, matching the two
frequencies modulo two.

\begin{lemma}\label{lem:weighted}
Suppose $0<z<1$, $z\to0$ and $kz\to\infty$. Put
\[
 D=\frac{\log 2}{\log(1+z)},\qquad r=\frac{D}{2k},\qquad a=1-r.
\]
Let $A$ be any nonempty set of integers with at most one element
per residue modulo $2^h$. Suppose that on the first $h$ bits of each
element the same deterministic prediction rule makes exactly $b$
mistakes. Then
\begin{equation}\label{eq:weighted}
 E_k(A)\le e^{h\eta(z,k)}z^{-bD}|A|^{2k-D},
 \qquad \eta(z,k)=o(1),
\end{equation}
where the loss is uniform in the rule, $h$, $b$ and $A$. The same
bound applies to a common injective affine image.
\end{lemma}

\begin{proof}
At depth zero $b=0$ and $|A|=1$. At a nonempty child of size $N_d$,
let $e_d$ be one if digit $d$ is a mistake and zero otherwise.
Condition the subsequent rule on $d$. By induction the corresponding
factor in \eqref{eq:carry} is at most
\[
 e^{(h-1)\eta(z,k)/(2k)}N_d^a z^{-r(b-e_d)} .
\]
Writing $p$ for the relative size of the mistake child, the two digit
weights after extracting the parent factors are therefore
\[
 u=(1-p)^a,\qquad w=p^a z^r.
\]
An empty child has weight zero. Modulo two, a tuple is compatible
exactly when it has an even number of mistaken digits, regardless of
the predicted bit. Its total weighted count, summed over compatible
tuples, is
\begin{equation}\label{eq:local}
 \frac{(u+w)^{2k}+|u-w|^{2k}}2 .
\end{equation}

We have $Dz\to\log 2$, $r=o(1)$ and eventually $a\ge1/2$.
H\"older with exponents $1/a,1/r$ gives
$(u+w)^{2k}\le(1+z)^D=2$. If $p\ge\sqrt{z/k}$, then
\[
 |u-w|^{2k}\le\max\{e^{-2a\sqrt{kz}},z^D\}=o(1).
\]
For $p<\sqrt{z/k}$ put $s=p/z\le(kz)^{-1/2}$. Concavity gives
$u\le1-ap$, while $w=zs^a$ and
$s^a-s=s^a(1-s^r)\le r s^a\log(1/s)$. Consequently
\[
 2k\log(u+w)\le Dz\big(s+s^a\log(1/s)\big)=o(1)
\]
uniformly, interpreting the right side continuously at zero.
Here both powers in \eqref{eq:local} are at most $\exp(o(1))$.
In both ranges we may thus bound \eqref{eq:local} by $e^{\eta(z,k)}$
with a single $\eta(z,k)\to0$. This proves the induction. Affine
invariance gives the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spheres}]
Choose $z=m/(tH)$. Then $z\to0$ and $kz\to\infty$. For one sign let
$A$ be the exceptional part of the image of $\mathcal U_m$. If it
is nonempty, \eqref{eq:energy} and \eqref{eq:weighted} give
\[
 \begin{aligned}
 \log |A|&\le -m\log z+\frac{(t+o(1))\log X+H\eta(z,k)}{D}\\
          &=-m\log z+(t+o(1))H\log(1+z)\\
          &=m\log(H/m)+m+m\log t+o(m).
 \end{aligned}
\]
We used $\log X=(H+1)\log2$ and $H/D=O(m)$. Stirling's formula
gives
\begin{equation}\label{eq:stirling}
 \log\binom Hm=m\log(H/m)+m+O(m^2/H+\log(m+1)).
\end{equation}
The error is $o(m)$, as is the logarithm of the factor two when both
signs are used. This proves \eqref{eq:main}.

For sharpness, replace the exceptional set by the artificial set of
all $X+2u$ with $0\le u<2^L$, where $L=\lfloor tH\rfloor$.
For every nonempty subset $A$, its $k$-fold sumset $kA$ has cardinality
at most $k2^L$. Cauchy--Schwarz on the representation counts gives
\[
 E_k(A)\ge\frac{|A|^{2k}}{|kA|}\ge\frac{|A|^{2k}}{k2^L}.
\]
This implies \eqref{eq:energy} since $\log k=o(H)$. Predicting zero,
the exceptional fraction is
\[
 \frac{\binom Lm}{\binom Hm}
 =\prod_{i=0}^{m-1}\frac{L-i}{H-i}=(t+o(1))^m.
\]
The same artificial set can serve for both signs. This example
concerns the information in \eqref{eq:energy} alone and makes no
assertion about where actual prime exceptions occur.
\end{proof}

\paragraph{Limits of the hypothesis.}
If $km=o(H)$, the entire sphere about zero is compatible with
\eqref{eq:energy}. Before the affine map, a sum of $k$ strings has at
most $d=km$ ones, since each binary carry reduces the total number
of ones. It has at most $N=H+\lceil\log_2 k\rceil$ bits. Thus for
$d>0$ the sumset has size at most
$\sum_{i\le d}\binom Ni\le(eN/d)^d=\exp(o(H))$ eventually, using
$\log k=o(H)$. The inequality follows by evaluating $(1+d/N)^N$
and keeping terms of degree at most $d$. For $d=0$ the sumset is a
singleton. The preceding Cauchy--Schwarz argument applies to every
subset.

The condition $m\to\infty$ matters when combining two signs at general
orders. For example, take $m=1$, $t<1/2$, $k=H^2$ and zero predictions.
Give the two tests disjoint blocks of $\lfloor tH\rfloor$ consecutive
positions. For each test declare exceptional all strings with a single
one in its block. After translation and dilation the same sumset
estimate as in the sharpness proof applies to each test. Their union
has fraction tending to $2t$.

\section{Applications to finite Collatz trajectories}\label{sec:collatz}

Consider the accelerated map
\[
 T(x)=
 \begin{cases}
  x/2 & \text{if $x$ is even},\\
  (3x+1)/2 & \text{if $x$ is odd}.
 \end{cases}
\]
We use the parity of $T^i(x)$ at step $i$, starting with $i=0$.
For a given $H$ restrict $x$ to $[2^H,2^{H+1})$. At time $j$ apply
the chosen tests to $n_j=2T^j(x)$ at the unique dyadic scale $X_j$
such that $X_j\le n_j<2X_j$. Assume Hypothesis~\ref{hyp:energy}
at dyadic scales with the order \eqref{eq:order} and common thresholds.
Fix $0\le v<1$ and put
\begin{equation}\label{eq:gamma}
 c_0=\log_2(3/2),\qquad \gamma=v+t(1+c_0 v).
\end{equation}
We call a start exceptional if any chosen test fails at any integer
time $0\le j\le vH$.

\begin{lemma}\label{lem:parity}
A parity word of length $i$ specifies a unique residue class modulo
$2^i$, and conversely. On a fixed word containing $s$ odd steps,
$T^i$ is affine of slope $3^s/2^i$. In particular each length-$H$
word occurs for exactly one start in the stated interval. For
$0\le j\le vH$ the scales satisfy
\begin{equation}\label{eq:scales}
 H-j\le\log_2 X_j\le H+c_0j+O(1).
\end{equation}
\end{lemma}
\begin{proof}
The word and slope assertions hold at length zero. The two lifts of a
residue modulo $2^i$ can be represented by integers differing by $2^i$.
Their $i$th iterates differ by $3^s$, an odd number, so the next
parity distinguishes the lifts. The slope follows by composing with
the prescribed branch of $T$. This proves both assertions by induction.
The interval of starts is a complete residue system. Finally
$T(y)\ge y/2$ and $T(y)+1\le3(y+1)/2$ give
\[
 2^{H-j}\le T^j(x)\le(3/2)^j(2^{H+1}+1).
\]
Applying the dyadic convention to twice this value gives
\eqref{eq:scales}.
\end{proof}

\begin{corollary}[One free parity per block]\label{cor:blocks}
Fix an integer $\ell\ge3$ and take $H=\ell h$. Let the parity be
free at steps $0,\ell,\ldots,(h-1)\ell$ and specify every other
parity as a function of its predecessors. Of the $M=2^h$ starts,
at most $M^{\gamma+o(1)}$ are exceptional when $\gamma<1$.
If every forced parity is odd, all starts satisfy
\[
 T^H(x)/x\ge(3^{1-1/\ell}/2)^H .
\]
\end{corollary}

\begin{proof}
Lemma~\ref{lem:parity} gives the count of starts. Fix $j$ and the first
$d=\lceil j/\ell\rceil$ blocks, at a cost of at most $2^d$ choices.
The next $d\ell-j$ parities starting at time $j$ are now known. Thus
$y=T^j(x)$ lies in a common residue class $c\bmod 2^{d\ell-j}$.
The integers
\[
 (y-c)/2^{d\ell-j}
\]
form a digit tree of depth $h-d$ in base $2^\ell$. Indeed, after any
fixed prefix, the next block offers two choices of parity word.
Their first parities differ. By the lift argument of
Lemma~\ref{lem:parity} the corresponding block digits differ in their
lowest bit, and hence by a unit modulo $2^\ell$. A final residue fixes
all the remaining parities and so specifies a single start. On the
fixed prefix $T^j$ is injective.

For each scale $X_j$, apply Theorem~\ref{thm:tree} to the affine map
back to $2y$. By \eqref{eq:scales}, $\log X_j\gg_v H$, so all errors
are uniform. Including the prefixes, this gives at most
\[
 2^{d+(t+o(1))(H+c_0j+O(1))/\ell}
 \le M^{\gamma+o(1)}
\]
starts at each time and scale. There are $O(H^2)$ such pairs, costing
$M^{o(1)}$. With all forced parities odd there are at least $H-h$
odd steps. Dropping their positive additive terms gives the growth
bound.
\end{proof}

\begin{corollary}[Few even steps]\label{cor:even}
Take $m=o(H)$ with $m/(\log H)^2\to\infty$. Among the $\binom Hm$
starts with exactly $m$ even steps in the first $H$, the exceptional
fraction is at most $(\gamma+o(1))^m$ when $\gamma<1$.
Every such start satisfies $T^H(x)/x\ge3^{H-m}/2^H$.
\end{corollary}

\begin{proof}
The count and growth follow as above. Fix the first $j$ parities,
including $b$ even steps. On the $H-j$ low bits of $y=T^j(x)$,
predict the unique bit giving odd parity at each step, given the bits
already read. The lift argument proves this rule exists. There are
exactly $m-b$ mistakes. The residue modulo $2^{H-j}$ determines the
suffix word and hence, with the fixed prefix, the original start.

Take $z=m/(\gamma H)$ in Lemma~\ref{lem:weighted}. Uniformly over
the scales in \eqref{eq:scales},
$k_*(X_j)\asymp_v H/(\log H)^2$, so $k_*(X_j)z\to\infty$.
Comparing \eqref{eq:weighted} for the affine image $2y$ with
\eqref{eq:energy} at a given sign and scale bounds the count for this
prefix by
\[
 z^{-m+b}(1+z)^{t(H+c_0j)+o(H)} .
\]
Indeed division by $D=\log2/\log(1+z)$ converts the logarithmic
losses $o(H)$ to $o(m)$. Summing the prefix weights costs at most
$\sum_b\binom jb z^b=(1+z)^j$. Since $j+t(H+c_0j)\le\gamma H$,
the total count over all times, scales and signs is at most
\[
 z^{-m}(1+z)^{\gamma H+o(H)}\exp(o(m)),
\]
where the polynomial number of terms contributes $\exp(o(m))$.
Substitute $z=m/(\gamma H)$ and subtract \eqref{eq:stirling} from
the logarithm of this bound. The resulting upper bound for the
logarithm of the exceptional fraction is $m\log\gamma+o(m)$.
\end{proof}

For example, $v=0.8$ gives $\gamma<0.982$ at $t=0.12348$ and
$\gamma<0.990$ at $t=29/225$ for sums alone. These are statements
about prime representations along finite trajectories. They give no
conclusion about eventual descent, cycles or divergence.

\section{An independent fourth-moment hypothesis}\label{sec:arcs}

We now derive \eqref{eq:energy} for both signs from a single type of
estimate for a smoothed prime sum. We first specify the approximation
and the cutoffs, since the difference test requires a left summand in
a prescribed interval. For any smooth nonincreasing $\psi$ on
$[0,\infty)$ equal to one on $[0,1/2]$ and zero on $[1,\infty)$,
write
\[
 S(\theta)=\sum_{m\ge1}\Lambda(m)\psi(m/Y)e(m\theta),\qquad
 T(\theta)=\sum_{m\ge1}\psi(m/Y)e(m\theta),
\]
where $\Lambda$ is the von Mangoldt function. In this section $T$
denotes an exponential sum. Partition $\T$ at the mediants of
successive reduced fractions of order $Q=\lfloor\sqrt Y\rfloor$,
using periodic continuation at zero. Within the cell of $a/r$ write
$\theta=a/r+\beta$ and put
\[
 M(\theta)=\frac{\mu(r)}{\varphi(r)}T(\beta),\qquad
 D(\theta)=S(\theta)-M(\theta),
\]
where $\mu$ is the M\"obius function and $\varphi$ is Euler's totient.

\begin{hypothesis}[Fourth moment]\label{hyp:fourth}
For each fixed cutoff used below, each $\delta>0$ and all sufficiently
large $Y$,
\begin{equation}\label{eq:h}
 \int_\T |D(\theta)|^4\,d\theta\ll_{\psi,\delta} Q^{19/4+\delta}.
\end{equation}
\end{hypothesis}

Zhou, Zou, Yang, Miao and Yang \cite[pp.~4, 8 and Proposition~6.2,
p.~25]{zhou} state this bound under Dirichlet GRH, using $Y=4X_0$.
Here $X_0$ takes the values $X/2,X,2X$. We assume \eqref{eq:h}
directly for the specified cutoffs. A result for a single internally
chosen cutoff would require a separate justification to apply to all
these choices. See also the discussion in \cite[p.~28]{zhou}.

\begin{theorem}\label{thm:arcs}
Under Hypothesis~\ref{hyp:fourth} there exist fixed $b_+,b_-,C>0$
such that for every $0<\varepsilon<1/4$, all sufficiently large $X$
depending on $\varepsilon$, every integer $k\ge1$ and every nonempty
subset $A$ of either $S_+(X)$ or $S_-(X)$,
\begin{equation}\label{eq:arcenergy}
 E_k(A)\gg_\varepsilon
 |A|^{2k}X^{-3/8-\varepsilon}\big(C(\log X)^2\big)^{-2k}.
\end{equation}
In particular Hypothesis~\ref{hyp:energy} holds with $t=3/8$
uniformly for $1\le k\le K(X)$ whenever
$K(X)=o(\log X/\log\log X)$.
\end{theorem}

We prove the theorem in the following steps. The Fourier coefficient
of $F$ at $n$ is $\widehat F(n)=\int_\T F(\theta)e(-n\theta)\,d\theta$.

\subsection{Weights for the two signs}

Use weights $w_L,w_R$ on positive integers and let $S_i,T_i$ be their
sums with and without $\Lambda$, for $i=L,R$. For the sum test take
$w_L(m)=w_R(m)=\psi(m/(4X))$. For the difference test choose
\[
 w_R(m)=\psi(m/(8X)),\qquad
 w_L(m)=\psi_1(m/(2X))-\psi_2(m/(2X)).
\]
Choose $\psi_1,\psi_2$ with smooth decreasing transitions from one to
zero on $[4/5,9/10]$ and $[3/5,7/10]$, respectively, constant on
either side. Such cutoffs are obtained by integrating a normalized
smooth positive bump on each transition interval. We apply
\eqref{eq:h} to each cutoff separately. For differences
$0\le w_L\le1$, with positive weight only in $(6X/5,9X/5)$ and a
plateau of height one on $[7X/5,8X/5]$. Whenever $w_L(m)>0$,
$m+n\in(2X,4X]$ and $w_R(m+n)=1$.

With the weights chosen separately for each sign define
\[
 F_+=S_LS_R,\qquad F_-=\overline{S_L}S_R,\qquad
 U_+=T_LT_R,\qquad U_-=\overline{T_L}T_R .
\]
The coefficients $J_\pm(n)=\widehat U_\pm(n)$ without $\Lambda$ satisfy
\begin{equation}\label{eq:J}
 J_+(n)=n-1,\qquad
 J_-(n)=\sum_{m\ge1}w_L(m)w_R(m+n)\ge X/5-O(1).
\end{equation}
Both are $O(X)$. For the first identity, the weights are one for
every possible positive summand.

\subsection{Common major arcs}

Fix $\varepsilon$ as in the theorem and set $P=X^{5/16-\varepsilon/4}$.
Let $\Maj$ be the union over reduced $a/r$ with $1\le r\le P$
of the arcs $|\beta|\le P/(rX)$ about $a/r$, counting $0/1$ once.
Write $\Min=\T\setminus\Maj$. At all three scales $Y=2X,4X,8X$,
each indicated arc lies in the Farey cell of its center. Indeed the
distance to the mediant with a neighbor of denominator $r'$ is
$1/(r(r+r'))\ge1/(2rQ)$, since consecutive Farey fractions have
cross-determinant of absolute value one. We have $2PQ<X$ eventually.
The arcs are therefore disjoint, with $|\Maj|\ll P^2/X$ by summing
their lengths.

On these arcs put $M_i=\mu(r)T_i(\beta)/\varphi(r)$ and $D_i=S_i-M_i$.
The centers agree for the different scales. By \eqref{eq:h} with
$\delta=\varepsilon/2$, the fourth moment of each individual
discrepancy is $O_\varepsilon(X^{19/8+\varepsilon/4})$. This also
bounds the fourth moment on $\Maj$ of the difference of the two left
discrepancies. Cauchy--Schwarz gives
\[
 \int_{\Maj}|D_i|^2
 \ll_\varepsilon (P^2/X)^{1/2}X^{19/16+\varepsilon/8}
 =X^{1-\varepsilon/8}.
\]
Parseval yields $\|S_i\|_2\ll\sqrt X\log X$, hence
$\|M_i\|_{L^2(\Maj)}\ll_\varepsilon\sqrt X\log X$.
The product errors are $D_L S_R$ and $M_L D_R$, with the left
factors conjugated for differences. Another application of
Cauchy--Schwarz shows that replacement of both $S_i$ by $M_i$ on
$\Maj$ changes each Fourier coefficient by
$O_\varepsilon(X^{1-\varepsilon/16}\log X)=o(X)$.

\subsection{Evaluating the main term}

Write $c_r(n)=\sum_{a\bmod r,\ (a,r)=1}e(an/r)$. The model factor
$\mu(r)/\varphi(r)$ is real, so for either sign the model coefficient
on the major arcs is
\begin{equation}\label{eq:model}
 \sum_{r\le P}\frac{\mu(r)^2 c_r(-n)}{\varphi(r)^2}
 \int_{|\beta|\le P/(rX)} U_\pm(\beta)e(-n\beta)\,d\beta .
\end{equation}
By bounded variation of the weights and partial summation of a
geometric progression,
\begin{equation}\label{eq:geometric}
 |T_i(\beta)|\ll \frac{X}{1+X|\beta|}\qquad (|\beta|\le1/2).
\end{equation}
Indeed the partial sums are bounded by a constant times
$\min(X,|\beta|^{-1})$ on the support. Extending each integral in
\eqref{eq:model} to $[-1/2,1/2]$ gives $J_\pm(n)$ with error
$O(Xr/P)$ by integrating the square of \eqref{eq:geometric}.
The sum over numerators has already been taken.

For $0<\rho<1/2$, the prime product formulas imply
$\varphi(r)^{-1}\ll_\rho r^{-1+\rho}$ and
$\tau(n)\ll_\rho n^\rho$ for the divisor count $\tau$. Indeed
$(1-1/p)^{-1}\le p^\rho$ and $j+1\le 2^j\le p^{\rho j}$ for all
large primes $p$, and each remaining prime costs a bounded factor.
M\"obius inversion gives
$c_r(n)=\sum_{d\mid(r,n)}d\mu(r/d)$. Substitution of $r=dm$ gives
\[
 \begin{aligned}
 \sum_{r\le P}\frac{r|c_r(n)|}{\varphi(r)^2}
 &\ll_\rho P^{2\rho}\sum_{d\mid n}\sum_{m\le P/d}m^{-1}
 \ll P^{2\rho}\tau(n)\log(2P),\\
 \sum_{r>P}\frac{|c_r(n)|}{\varphi(r)^2}
 &\ll_\rho \sum_{d\mid n}d^{-1+2\rho}
                      \sum_{m>P/d}m^{-2+2\rho}
 \ll_\rho \tau(n)P^{-1+2\rho}.
 \end{aligned}
\]
In the second line, for $d>P$ use the bounded full inner sum and
$d^{-1+2\rho}\le P^{-1+2\rho}$. With $\rho=1/16$ and $P\ge X^{1/4}$
the combined error in the model coefficient is
$O(X^{1+1/16}P^{-7/8}\log(2P))=o(X)$ uniformly in $n$.

Consequently \eqref{eq:model} is $J_\pm(n)\Sg(n)+o(X)$, with
the absolutely convergent series
\[
 \Sg(n)=\sum_{r\ge1}\frac{\mu(r)^2c_r(-n)}{\varphi(r)^2}.
\]
The Chinese remainder theorem gives multiplicativity in $r$ of
$c_r(-n)$. At a prime $\ell$ its value is $\ell-1$ for $\ell\mid n$
and $-1$ otherwise. For even $n$ the Euler product therefore gives
\[
 \Sg(n)=s_0\prod_{\substack{\ell\mid n\\\ell>2}}
                   \frac{\ell-1}{\ell-2},
 \qquad
 s_0=2\prod_{\ell>2}\left(1-\frac{1}{(\ell-1)^2}\right)>0,
\]
where both products run over primes. Positivity follows from
convergence of $\sum_{\ell>2}(\ell-1)^{-2}$. By \eqref{eq:J} we may
take $\kappa=s_0/20$ independently of $\varepsilon$ and obtain,
for all sufficiently large $X$,
\begin{equation}\label{eq:major}
 \operatorname{Re}\int_{\Maj}F_\pm(\theta)e(-n\theta)\,d\theta
 \ge 2\kappa X\qquad (n\in[X,2X]\cap2\mathbb Z).
\end{equation}

\subsection{Minor arcs and the energy lower bound}

On $\Min$ use each individual cutoff's own Farey cells. In a cell of
denominator $r\le P$ the displacement satisfies $|\beta|>P/(rX)$.
For $r>P$ integrate over the whole cell. By \eqref{eq:geometric}
a single center costs $O(X^3(1+P/r)^{-3})$ before multiplication by
the fourth power of the model coefficient. This includes the case
$r>P$ since then $(1+P/r)^{-3}\ge1/8$. Counting $\varphi(r)$ centers
per denominator gives
\[
 \begin{aligned}
 \int_{\Min}|M|^4
 &\ll X^3\sum_{r\le Q}\varphi(r)^{-3}(1+P/r)^{-3}\\
 &\ll X^{3+o(1)}P^{-2}=X^{19/8+\varepsilon/2+o(1)}.
 \end{aligned}
\]
Here $\varphi(r)^{-3}\le X^{o(1)}r^{-3}$ uniformly for $r\le Q$,
and $\sum_{r\ge1}(r+P)^{-3}\ll P^{-2}$. Combining with
\eqref{eq:h} and using the triangle inequality also on the two left
cutoffs yields $\int_{\Min}|S_i|^4\ll_\varepsilon X^{19/8+\varepsilon}$.
Thus for $G=1_{\Min}F_\pm$, Cauchy--Schwarz and Parseval give
\begin{equation}\label{eq:norms}
 \|G\|_1\le C_1 X(\log X)^2,\qquad
 \|G\|_2^2\le B_\varepsilon X^{19/8+\varepsilon},
\end{equation}
with $C_1\ge1$ absolute.

The full coefficient satisfies
\[
 0\le\widehat F_\pm(n)\le
 (\log(8X))^2 R_\pm(n)+O(\sqrt X(\log X)^3).
\]
Indeed the weights lie in $[0,1]$ and every contributing prime pair
obeys the required restrictions. There
are $O(\sqrt X\log X)$ higher prime powers up to $8X$. Fixing such
an entry and its position determines the other entry. Choose
$b_+=b_-=\kappa/32$. On the relevant exceptional set the prime
contribution is at most $8b_\pm X$, so for large $X$ the full
coefficient is at most $\kappa X$. By \eqref{eq:major},
$\operatorname{Re}\widehat G(n)\le-\kappa X$ throughout this set.

For any nonempty subset $A$ of that set, sum the last inequality and
apply H\"older to get
\[
 \kappa X|A|\le\int_\T |G||f_A|
 \le \|G\|_1^{1-1/k}\|G\|_2^{1/k} E_k(A)^{1/(2k)}.
\]
The factors are $|G|^{1-1/k}$, $|G|^{1/k}$ and $|f_A|$ with exponents
$k/(k-1),2k,2k$, omitting the first factor for $k=1$. Raising to
$2k$ and using \eqref{eq:norms} gives
\[
 E_k(A)\ge
 \frac{\kappa^{2k}|A|^{2k}X^{-3/8-\varepsilon}}
 {B_\varepsilon(C_1(\log X)^2)^{2k-2}}.
\]
In particular $B_\varepsilon$ occurs only once. This proves
\eqref{eq:arcenergy} with $C=C_1/\kappa$. If
$k\le K(X)=o(\log X/\log\log X)$, the logarithm of the
$k$-dependent loss is $o(\log X)$ uniformly. Since $\varepsilon$
is arbitrary and the thresholds are fixed independently of it, this
proves the final assertion of Theorem~\ref{thm:arcs}.\hfill$\square$

\disclosure


\begin{thebibliography}{9}
\bibitem{acpp}
I.~Alth\"ofer, D.~Chen, A.~Perelli and J.~Pintz.
\newblock The exceptional set of Goldbach numbers among polynomial values.
\newblock \arxiv{2611.09386v1} (2026), \S\S3--4.

\bibitem{cumberbatch}
James Cumberbatch.
\newblock \href{https://doi.org/10.1017/S0004972724001096}{Digitally restricted sets and the Goldbach conjecture}.
\newblock \emph{Bull. Aust. Math. Soc.} \textbf{111} (2025), no.~3,
469--477. Preprint \arxiv{2402.07921v1}.

\bibitem{droll}
Andrew D.~Droll.
\newblock Goldbach's conjecture holds for all but $O(X^{0.129})$ even numbers up to $X$.
\newblock \href{https://hexagonmath.org/2611.01394v1}{Hexagon 2611.01394v1} (2026).

\bibitem{kovac}
Vjekoslav Kova\v{c}.
\newblock \href{https://doi.org/10.1016/j.jmaa.2023.127510}{On binomial sums, additive energies, and lazy random walks}.
\newblock \emph{J. Math. Anal. Appl.} \textbf{528} (2023), no.~1,
127510. See \arxiv{2206.01591v5}, Corollary~2.

\bibitem{liliu}
Huixi Li and Zhixin Liu.
\newblock Fourth moments of prime exponential sums and exceptional sets for sums and differences of primes.
\newblock \arxiv{2610.26756v1} (2026).

\bibitem{wang}
Yafu Wang.
\newblock Exact Endpoint Bounds and Uniform Growing-Order Additive Energy for the Binary Goldbach Exceptional Set.
\newblock \href{https://hexagonmath.org/2612.00686v1}{Hexagon 2612.00686v1} (2026).
See \href{https://hexagonmath.org/pdf/2612.00686v1\#page=4}{Theorem~1.1(ii), p.~4}
and \href{https://hexagonmath.org/pdf/2612.00686v1\#page=5}{Theorem~1.2, p.~5}.

\bibitem{zhou}
Tianbao Zhou, Lutong Zou, Kairui Yang, Xu Miao and Tong Yang.
\newblock A mean-square estimate for the binary Goldbach problem under Dirichlet GRH.
\newblock \href{https://hexagonmath.org/2612.01454v1}{Hexagon 2612.01454v1} (2026).
See \S2, pp.~4, 8,
\href{https://hexagonmath.org/pdf/2612.01454v1\#page=25}{\S6.6, Proposition~6.2, p.~25},
and p.~28.
\end{thebibliography}
\end{document}